%% file: paper.tex
\documentclass[11pt,letterpaper]{article}
\input{preamble}
\newcommand{\shorttitle}{Detecting a positive Laplace pole on unit intervals}
\hypersetup{pdftitle={Detecting a positive Laplace pole on unit intervals},pdfauthor={Robert Barritz}}
\DeclareMathOperator*{\esssup}{ess\,sup}
\begin{document}
\paperheading{\shorttitle}
\noindent\textbf{Abstract.}
Can a positive Laplace pole be invisible throughout a unit interval arbitrarily far out?
For real functions bounded by \(C\exp\sqrt{1+u}\), the answer depends on the growth of the regular part in a strip across the imaginary axis. In minimal quadratic type, for every \(\varepsilon>0\) the essential supremum on every sufficiently late unit interval exceeds the residue minus \(\varepsilon\). Finite quadratic type admits a smooth example with residue one that is negative throughout infinitely many prescribed unit intervals. For a variable width \(H(U)\), the exact universal conditions are \(\liminf H(U)>0\) in minimal type and \(H(U)\to\infty\) in finite type.

\para{Assurance status}
Both theorems are provisional. Codex developed and reconstructed the proofs. Claude examined both proofs in private Revision 1, and GPT reconstructed them in the 24 November Version 1 review copy. Exact arithmetic checks finitely many polynomial cases. The analytic estimates rely on written proofs and still need further scrutiny. No human mathematical examination is recorded.

\section{What one unit interval detects}
Write \(\Lapl f(z)=\int_0^\infty f(u)\e^{-zu}\,du\). Throughout, \(f\) is real and locally integrable,
\[
 |f(u)|\le C\exp\sqrt{1+u},\qquad \Lapl f(z)=a/z+E(z)\quad(\Re z>0),
\]
where \(a>0\) and \(E\) extends holomorphically to \(\Re z>-d\) for some \(d>0\). For every compact interval \(J\subset(-d,\infty)\) put
\[
 M_J(t)=\sup_{\sigma\in J}\log(1+|E(\sigma+it)|).
\]
We call the growth \emph{minimal quadratic type} if \(M_J(t)=o(t^2)\) and \emph{finite quadratic type} if \(M_J(t)=O_J(1+t^2)\), as \(|t|\to\infty\). These are vertical growth conditions. An \emph{admissible} function satisfies the hypotheses above and the type condition named in the statement. The type constants may depend on the function.

\begin{theorem}[Unit intervals]\label{unit}
In minimal quadratic type, for each \(\varepsilon>0\), every sufficiently late interval \([U,U+1]\) contains a set of positive measure on which \(f>a-\varepsilon\).
In finite quadratic type, given any unbounded set of left endpoints, there exist a real smooth \(f\) with \(a=1\) and \(E\) entire, and a sequence \(U_n\to\infty\) in that set, such that \(f\le-2/3\) on all of \([U_n,U_n+1]\).
\end{theorem}

The pole contributes the constant \(a\) to a normalized average. To recover it on a unit interval, we need enough bandwidth to suppress errors of size \(\exp\sqrt U\) outside the interval. The decisive bandwidth is a constant times \(\sqrt U\). The crux is \eqref{cancel}. At center \(X\) we integrate by parts \(N\asymp X\) times. Cauchy estimates leave a factor \((\e/8)^N\), enough to absorb the minimal-type cost \(\exp(o(X))\). In finite type we first choose a small bandwidth coefficient and then a large fixed interval length. To hide the pole, we build a polynomial of high frequencies that stays close to one throughout a short arc, and place a separate copy at each chosen center. Earlier prescribed gaps for signed measures \cite{pc} and zero-free trigonometric arcs \cite{ko} are discussed in Section~\ref{context}.

\section{Classification of the widths}\label{width}
For any function \(H:[0,\infty)\to(0,\infty)\), say that its windows \emph{detect the pole} for \(f\) if
\begin{equation}\label{detect}
 \liminf_{U\to\infty}\ \esssup_{u\in[U,U+H(U)]} f(u)\ \ge a .
\end{equation}
No regularity of \(H\) is needed. All essential suprema use Lebesgue measure.
\begin{theorem}[Width classification]\label{class}
In minimal quadratic type, \eqref{detect} holds for every admissible \(f\) exactly when \(\liminf_{U\to\infty}H(U)>0\).
In finite quadratic type it holds for every admissible \(f\) exactly when \(H(U)\to\infty\).
In each failure case one smooth example, with \(a=1\) and \(E\) entire, satisfies \(f\le-2/3\) throughout infinitely many of the prescribed windows with left endpoints tending to infinity.
\end{theorem}

In finite type a sufficiently long fixed interval works for each individual \(f\). Its required length may depend on \(f\). The second assertion of Theorem~\ref{class} concerns a single width prescription that works for the whole class.

\subsection{A positive average with two frequency scales}
Take the fixed half-width \(h>0\), center \(X=U+h\) and
\(\delta=1/(2\sqrt{1+X})\). The tangent line at \(X\) gives
\begin{equation}\label{tangent}
 |f(u)-a|\,\e^{-\delta(u-X)}\le (C+a)\exp\sqrt{1+X}\qquad(u\ge0).
\end{equation}
For \(r=d/2,\ T=\tau\sqrt X,\ m=\lfloor Th/2\rfloor,\ N=\lfloor rX/8\rfloor\), use
\[
 K(v)=\sinc(Tv/m)^{2m}\sinc(rv/N)^{2N},\qquad
 \sinc y=\sin(y)/y,\quad \sinc 0=1 .
\]
The parameters \(h,\tau>0\) are fixed as \(X\to\infty\), so \(m,N\ge1\) eventually.
Both powers are even, so \(K\ge0\). The first factor controls the mass outside the interval. The second supplies \(N\) derivatives at a fixed cost in bandwidth. On \(-1/T\le v\le0\) the weighted kernel \(\e^{-\delta v}K(v)\) has integral at least \(c/T\) for all large \(X\). Indeed the arguments have sizes at most \(1/m\) and \(r/(NT)\), so both powers are bounded below using \(\sinc y\ge1-y^2/6\) near zero. Outside \([-h,h]\) we instead have
\begin{equation}\label{tail}
 \int_{|v|>h}K(v)\,dv
 \le \frac{2h}{2m-1}\left(\frac{m}{Th}\right)^{2m}
 \ll T^{-1}4^{-m}.
\end{equation}
Consequently the absolute contribution of \(f-a\) outside the window, with the tilt and kernel, is \(o(1/T)\) whenever \(\tau h\log4/2>1\).

\subsection{The signed integral on the half-line}
Let \(Q\) be the convolution of \(2m\) uniform probabilities on \([-T/m,T/m]\) and \(2N\) on \([-r/N,r/N]\). Its characteristic function is \(K\) and its support lies in \([-2(T+r),2(T+r)]\). Write \(q\) for one uniform density on \([-r/N,r/N]\) and \(Q_0\) for the convolution of the first \(2m\) factors. Its two jumps give \(\|Dq\|_{\rm TV}=N/r\). Since \(D(\mu*\nu)=(D\mu)*\nu=\mu*(D\nu)\), we may place each derivative on a different copy:
\[
 D^jQ=Q_0*(Dq)^{*j}*q^{*(2N-j)},\qquad
 \|D^jQ\|_{\rm TV}\le(N/r)^j\quad(0\le j\le N).
\]
Symmetry and absolute convergence on \(\Re z=\delta\) now give
\[
 I=\int_0^\infty(f(u)-a)\e^{-\delta(u-X)}K(u-X)\,du
   =\e^{\delta X}\int \e^{itX} E(\delta+it)\,dQ(t).
\]
Here subtracting the constant \(a\) removes exactly \(a/z\). Let \(A_X\) be the maximum of \(1+|E|\) on the circles of radius \(r\) about \(\delta+it\) for \(t\in\supp Q\). They all lie in one fixed closed substrip of \(\Re z>-d\) for large \(X\). Cauchy's inequality bounds the \(k\)th derivative along the line by \(A_X k!r^{-k}\). Set \(G(t)=E(\delta+it)\). Pairing \(D^N(GQ)\) with \(\exp(itX)\) multiplies the original pairing by \((-iX)^N\). Compact support removes boundary terms. The product rule gives the measure
\[
 D^N(GQ)=\sum_{j=0}^{N}\binom Nj G^{(N-j)}D^jQ .
\]
Taking its total variation and using the two derivative estimates gives
\begin{align}
 |I|&\le \e^{\delta X}A_X\,\frac{N!}{(rX)^N}\sum_{j=0}^N \frac{N^j}{j!}
 \le \e^{\delta X} A_X (\e/8)^N . \label{cancel}
\end{align}
In the sum, \(j\) derivatives fall on \(Q\) and \(N-j\) on \(E\), giving \(\binom Nj(N-j)!=N!/j!\). The last inequality uses \(N!\le N^N\) and \(N\le rX/8\).

In minimal type, \(\log A_X=o(X)\) for \emph{every fixed} \(\tau\). To see the uniformity, split the circle heights at a large fixed height. Compactness bounds the lower part. On the remainder use \(M_J(t)=o(t^2)\) and \(|t|\le2T+3r\). Since \(\delta X=O(\sqrt X)\), \eqref{cancel} gives \(I=o(1/T)\). For the unit interval take \(h=1/2,\ \tau=8\), which also meets the tail condition in \eqref{tail}. If \(f\le a-\varepsilon\) almost everywhere on such a window, positivity and the central mass give \(I\le-\varepsilon c/T+o(1/T)\), a contradiction for sufficiently large \(X\). For an arbitrary fixed \(h>0\), take \(\tau>2/(h\log4)\). A fixed subinterval then proves sufficiency whenever \(\liminf H>0\).

In finite type one has \(\log A_X\le B\tau^2 X+o(X)\), with \(B\) independent of fixed \(h,\tau\), since the same substrip and the height bound \(2T+3r\) work for all sufficiently large \(X\). First choose \(\tau\) with \(B\tau^2<(r/8)\log(8/\e)\). Then choose \(h>2/(\tau\log4)\). Equations \eqref{cancel} and \eqref{tail} again give the contradiction. Every width tending to infinity eventually contains this fixed interval length \(2h\). This proves the two sufficiency assertions.

\section{Hiding the pole on prescribed windows}\label{build}
Suppose the prescribed widths are bounded by \(D\) on an unbounded set of endpoints. Choose \(U_{n+1}>3U_n\) in that set and write \(L_n=H(U_n)>0\). The spacing keeps our modifications disjoint. Unit intervals correspond to \(L_n=1\). In the minimal-type failure case we may choose \(L_n\to0\).

\subsection{A high-frequency polynomial almost constant on an arc}
For integers \(m\ge1\) set
\[
 P_m(z)=z^m\sum_{j=0}^m {m+j-1\choose j}(1-z)^j .
\]
For instance \(P_1(z)=2z-z^2=1-(1-z)^2\). More generally the sum truncates the binomial series for \(z^{-m}\) about \(z=1\). This makes \(P_m\) close to one on an arc although its frequencies lie between \(m\) and \(2m\). Its coefficient \(\ell^1\)-norm is bounded by \(2^m\sum_{j=0}^m {m+j-1\choose j}=2^m{2m\choose m}\le8^m\). On the unit circle with \(|1-z|\le1/8\), bounding the omitted binomial coefficients by \(2^{m+j}\) gives
\begin{equation}\label{arc}
 |1-P_m(z)|\le2^m\sum_{j>m}4^{-j}=2^{-m}/3 .
\end{equation}

Fix \(U=U_n,\ L=L_n,\ m=\lfloor\sqrt U/8\rfloor,\ k=\lfloor U/8\rfloor\), omitting finitely many small endpoints. Convolve the indicator of \([U-U/8,U+U/8]\) with \(k\) centered uniform probabilities on \([-1/2,1/2]\) and one fixed smooth probability density supported on the same interval. The resulting \(w_U\) lies in \([0,1]\). The convolution radius is at most \(U/16+1/2\). For \(U\ge8\) this radius is at most \(U/8\), so the support lies in \([3U/4,5U/4]\). If \(U/16\ge L+1/2\), every shift used by the convolution stays in the rectangle for each point of \([U,U+L]\). Thus \(w_U=1\) throughout that interval for all sufficiently large \(U\), since \(L\le D\). Set
\[
 b_n(u)=-2w_U(u)\Re P_m\!\left(\exp\!\left(\frac{i(u-U-L/2)}{8L}\right)\right),
 \qquad f(u)=1+\sum_n b_n(u).
\]
On the window the absolute angle is at most \(1/16\), so \eqref{arc} yields \(f\le1-2(1-1/6)=-2/3\), including the endpoints. The smooth summands have disjoint supports. Their height is at most \(2\cdot8^m\), which on the support fits under a constant times \(\exp\sqrt{1+u}\), since \((\log8)/8<\sqrt{3/4}\).

\subsection{A bound at every height}
The Fourier modes in the trigonometric factor of \(b_n\) have \(\Omega_n\le|\xi|\le2\Omega_n\) with \(\Omega_n=m/(8L_n)\gg_D\sqrt{U_n}\). Let \(B_n=\Lapl b_n\), an entire function by compact support. For fixed \(R>0,\ |\Re z|\le R\), and \(|\Im z|\le\Omega_n/2\), we claim
\begin{equation}\label{block}
 |B_n(z)|\le A_R U_n \exp(B_R U_n)\,2\cdot8^m
       (D_R/\Omega_n)^k .
\end{equation}
Here \(A_R,B_R,D_R>0\) depend only on \(R\). Indeed the transform of the cutoff for a mode \(\xi\) is evaluated at \(w=z-i\xi\), where \(|w|\ge\Omega_n/2\). Each unit-box transform \((\exp(w/2)-\exp(-w/2))/w\) has modulus at most \(4\exp(R/2)/\Omega_n\). The rectangle contributes at most \(O(U_n\exp(2RU_n))\) and the smooth factor at most \(\exp(R/2)\). Summing the mode bounds gives \eqref{block}. At arbitrary height the simpler bound \(|B_n(z)|\le\exp(C'_R(1+U_n))\) follows by absolute integration.

The logarithm of the right side of \eqref{block}, divided by \(U_n\), tends to \(-\infty\), since \(k/U_n\to1/8\) and \(\Omega_n\to\infty\). Thus \(E=\sum_n B_n\) converges normally on compact sets. Disjointness and the time envelope justify termwise integration on \(\Re z>0\), so \(\Lapl f=1/z+E\) there. The pole is simple, with residue one.

The crux of the converse is to bound the sum at \emph{every} height. Normal convergence gives a bound on each compact set, whereas the type condition ranges over a whole vertical strip. For the strip estimate fix \(t=\Im z\). All terms with \(\Omega_n>2(|t|+1)\) together contribute \(O_R(1)\), by the summable majorant just proved (constants may depend on the chosen sequence). Each remaining index satisfies \(U_n\ll_D(1+|t|)^2\), and geometric spacing gives at most \(O_D(\log(2+|t|))\) such indices. The arbitrary-height bound gives \(\log(1+|E(z)|)=O_R(1+t^2)\), uniformly even on strips to the left of zero.

If \(L_n\to0\), then \(\Omega_n/\sqrt{U_n}\to\infty\). Given \(\eta>0\), discard a finite head to have \(U_n\le\eta\Omega_n^2\). Hence the largest remaining \(U_n\) below the height cutoff is at most \(4\eta(|t|+1)^2\). The finite head is uniformly bounded in height on the strip. Together, the head and all terms above the frequency cutoff are bounded by a constant depending on \(R,\eta\) and the sequence. The remaining sum has at most \(O_D(\log(2+|t|))\) terms, each bounded by
\[
 \exp\!\left(C'_R[1+4\eta(1+|t|)^2]\right).
\]
Here \(C'_R\) comes from absolute integration of a single block, before the head was chosen. Dividing the logarithm of one plus the bound for the full sum by \(t^2\) and taking the upper limit gives at most \(4C'_R\eta\), uniformly for \(|\Re z|\le R\). Sending \(\eta\) to zero proves minimal type. These estimates allow arbitrarily small positive \(L_n\) and use no ordering of the frequencies. They complete the necessity assertions of Theorem~\ref{class} and the unit example of Theorem~\ref{unit}.

\input{context}

\end{document}

%% file: preamble.tex
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.03in,top=.87in,bottom=.91in]{geometry}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!60!black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newcommand{\e}{\mathrm e}
\newcommand{\Lapl}{\mathcal L}

\newcommand{\sinc}{\operatorname{sinc}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\paperheading}[1]{\thispagestyle{plain}\begin{center}{\Large\bfseries #1\par}\vspace{6pt}Robert Barritz\par Prepared with substantive AI assistance\par{\small Preprint $\cdot$ Version 1 $\cdot$ 25 November 2026}\end{center}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

%% file: context.tex
\section{Comparison with earlier results}\label{context}
Popov and Chainikov \cite[Corollary~3 and Example~2]{pc} already prescribe gaps for a real jump measure. Their measure has zero mass on intervals \([y_j(1-\varepsilon(y_j)),y_j]\) for a prescribed decreasing \(\varepsilon\to0\) at their fixed centers \(y_j=\exp(2^j)\). The transform has simple poles at \((2m+1)\pi i\) and essential singularities at \(2m\pi i\), including zero \cite[pp.~1222, 1239]{pc}. In Theorem~\ref{class} one can choose an unbounded set of candidate endpoints before constructing a smooth density. The proof must also control the entire remainder on each vertical strip. Popov and Solodov \cite[Theorems~1 and~3]{ps} give related variation estimates and a construction preserving pole data. The unrestricted one-sided Landau criterion in \cite[Theorem~1]{landau} treats windows of positive lower relative length.

Debruyne's quantified Ingham--Karamata theorem \cite[Theorem~2.1, eq.~(2.9), arXiv version]{deb} permits a derivative barrier growing as an exponential of a fractional power. For comparison take the primitive
\[
 S(x)=\int_0^x(f(u)-a)\,du-E(0),
 \qquad \Lapl S(z)=\frac{E(z)-E(0)}{z}.
\]
If \(f\) is bounded, then \(S\) is Lipschitz and its transform extends across the imaginary axis, including zero by removability. The classical Ingham--Karamata theorem \cite[Theorem~1.1]{deb} gives \(S(x)\to0\). Hence \(\int_x^{x+1} f(u)\,du=a+o(1)\), which detects the pole even without a vertical type bound. With the square-root envelope, the competing exponents in \eqref{tail} are \(\sqrt{1+X}\) from \(f\) and \(m\log4\) from localization. They have the same scale when \(T=\tau\sqrt X\) and \(h\) is fixed. The converse uses this budget through \(8^m\) with \(m=\lfloor\sqrt U/8\rfloor\).

The time-domain term in the direct bound for \(S(x)\) with this envelope is a constant times \(\exp(\sqrt{1+x})/\lambda\), where \(\lambda\) is the frequency cutoff. At \(\lambda\asymp\sqrt x\) this term grows. Our window argument uses the additional tail factor \(4^{-m}\) in \eqref{tail}. Debruyne's quantified Wiener--Ikehara theorem \cite[Theorem~2.1, (2.9)]{wi} likewise retains a derivative-barrier term \(F_{\rm D}(x)/\lambda\) for unit auxiliary weight. These comparisons concern direct application of the estimates.

The extremal chirps in \cite{bdv} and the entire-transform examples in \cite{cnv} give antecedents for sharp Tauberian remainders. For phase \(u^{3/2}\) the sign intervals of a single cosine shrink on the scale \(u^{-1/2}\). Kozma and Oravecz \cite[Theorem~2]{ko} compute the supremal zero-free arc for symmetric consecutive frequency bands. Here the coefficient bound \(8^m\) measures how much of the time envelope is needed to produce the arc. The repeated boxes in \eqref{block} make infinitely many such arcs compatible with quadratic strip growth. The literature comparison is limited to the indicated statements.

\section*{Assurance and supporting material}
Theorems~\ref{unit} and~\ref{class} are candidate results under the written-proof route of the author's \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aimr}. Robert Barritz directed the study. Claude Fable suggested the original Landau-window question. Codex developed and reconstructed the present arguments and prepared the text and code. Claude Opus 5.5 reconstructed both proofs in private Revision~1. GPT-6 Astra Pro reconstructed both theorems in the 24 November Version~1 review copy. This edition expands two steps of those proofs.

The companion \texttt{laplace-unit-windows-v1-support.zip} contains the sources, claim map, exact arithmetic check and \emph{Verification and Reproducibility Report} at \texttt{verification/report.pdf}. Original material is offered under CC0 1.0 Universal. Cited works retain their applicable rights. Corrections identifying the edition and statement may be sent through \url{https://tally.so/r/XxVr7O}.